\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{array}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F_2}
\newcommand{\mcsp}{\mathsf{MCSP}}
\newcommand{\cdm}{C_{\mathrm{DM}}}
\newcommand{\leancommit}{c0bae7267c6d1164c334306bfbc9c1c9cf6c2f13}
\newcommand{\leancommitshort}{c0bae7267c}
\newcommand{\leansrc}[1]{%
  \href{https://github.com/mrlzla/cslib-frontier/blob/\leancommit/CslibFrontier/Computability/MCSP/#1}{\nolinkurl{#1}}}

\title{A Super-\texorpdfstring{$2N$}{2N} De Morgan Circuit Lower Bound\\
for the Minimum Circuit Size Problem}
\author{Uladzislau Artsemyeu}
\date{December 4, 2026}
\hypersetup{
  pdftitle={A Super-2N De Morgan Circuit Lower Bound for the Minimum Circuit Size Problem},
  pdfauthor={Uladzislau Artsemyeu},
  pdfkeywords={minimum circuit size problem, circuit lower bounds, De Morgan circuits, Lean}
}

\begin{document}
\maketitle

\begin{abstract}
Let \(\mcsp_m[s]\) decide whether an \(N=2^m\)-bit truth table has a
De Morgan circuit of size at most \(s\). We prove that every deterministic
De Morgan circuit for \(\mcsp_m[s]\) has size at least
\[
  \left(2+\frac{1}{105}\right)N-O\bigl(s\log(m+s+1)\bigr)
\]
for \(s\ge 12m+8\). Thus the bound exceeds \(2N\) asymptotically at
the cutoffs \(13m\) and \(m^2\), and at \(s=\lfloor N^\alpha\rfloor\) for any
fixed \(0<\alpha<1\). The proof tracks the gate inputs needed to certify
acceptance on the two constant truth tables. A circuit close to \(2N\)
has a small boundary of AND and OR components. We use rank-one
quadratic truth tables to fix that boundary while leaving a large
accepting subcube, which contradicts the sparsity of the YES set.
The finite circuit lower bound and its threshold specializations are
machine-checked in Lean~4.
\end{abstract}

\section{Introduction}

The Minimum Circuit Size Problem asks whether a Boolean function
given by its truth table has a small circuit \cite{KabanetsCai}.
We study exact threshold slices in which the circuit basis and size
cutoff for the represented function are fixed. Throughout the paper,
both the represented function and the decision circuit use the De Morgan
basis: fan-in-two AND and OR, unary NOT, and nullary constants.
Fan-out is unrestricted, and each gate, including each NOT or constant
gate, contributes one unit to the size. Input wires are free.
Write \(\cdm(h)\) for the minimum size in this model.

For \(m,s\ge 0\) let \(N=2^m\), and define
\(\mcsp_m[s](x)=1\) if the \(m\)-variable Boolean function represented by
\(x\in\{0,1\}^{N}\) has De Morgan circuit size at most \(s\).
There is a large literature on lower bounds for circuit minimization in
restricted computation models. Hirahara and Santhanam obtained a
near-quadratic De Morgan formula lower bound \cite{HiraharaSanthanam}.
Cheraghchi, Kabanets, Lu, and Myrisiotis obtained stronger formula
bounds and lower bounds for other restricted models \cite{CKLM}.
Here the decision circuit can reuse the output of any gate.

Chen, Li, and Yang \cite[Section~4.2]{CLY} identified a threshold near
\(2N\) in a hardness magnification theorem for MCSP and asked for
unconditional circuit lower bounds near \(2N\). Their magnification
hypothesis concerns probabilistic circuits over the full binary basis
and uses a specific range of represented-function size thresholds.
Wittcop \cite{Wittcop} proves a \(2N-O(N/\log N)\) lower bound for
deterministic full-binary-basis circuits deciding an exact MCSP slice
with cutoff \(m-1\), also over the full binary basis.
That proof uses local gate elimination and counts near-neighbor
configurations of truth-table positions.
Our result concerns deterministic De Morgan circuits, with the same
De Morgan basis for the represented functions, and cutoffs starting
at \(12m+8\).

\begin{theorem}[Exact MCSP lower bound]\label{thm:main}
For \(m,s\ge 0\), put
\[
 B(m,s)=(s+1)\bigl(2\lceil\log_2(m+s+1)\rceil+3\bigr),
 \qquad N=2^m .
\]
If \(12m+8\le s\), then
\begin{equation}\label{eq:integral}
  422N\ \le\
  210\bigl(\cdm(\mcsp_m[s])+1\bigr)+437 B(m,s).
\end{equation}
In particular,
\begin{equation}\label{eq:main}
  \cdm(\mcsp_m[s])
  \ \ge\ \left(2+\frac{1}{105}\right)N-\frac{437}{210}B(m,s)-1.
\end{equation}
\end{theorem}

\begin{corollary}\label{cor:thresholds}
At \(s=13m\) the loss in \eqref{eq:main} is \(O(m\log(m+1))\).
At \(s=m^2\) it is \(O(m^2\log(m+1))\).
More generally, if \(12m+8\le s=o(N/\log N)\) eventually, then
\[
  \cdm(\mcsp_m[s])\ge (2+1/105-o(1))N .
\]
At \(m=32\), the integral bound gives
\(\cdm(\mcsp_{32}[416])\ge 8{,}630{,}820{,}819\) and
\(\cdm(\mcsp_{32}[1024])\ge 8{,}630{,}785{,}718\).
\end{corollary}

\begin{proof}
The first two cutoffs satisfy \(12m+8\le s\) for \(m\ge8\) and \(m\ge13\),
respectively. The two error terms follow by substitution into \(B(m,s)\).
In the more general range \(\log_2(m+s+1)=O(m)\), so \(B(m,s)=o(N)\).
For the finite examples the description bounds at \(s=416\) and \(s=1024\)
are \(8757\) and \(25625\), respectively. Substituting these into
\eqref{eq:integral} and rounding up gives the stated integers.
\end{proof}

\paragraph{Proof overview.}
Sparsity bounds the number of input positions that can vary freely
in any subcube contained in the YES set. First trace the demands made by certificates
at \(0^N\) and \(1^N\). At each gate, count how many different wire-value
pairs the two certificates request. The deficit in this count, together
with repeated requests across gates, is an exact measure of the gates
available above the basic two-certificate bound.

The structural part of the proof extracts AND and OR components
from the two demand traces. In a circuit with small deficit, the sum of
the number of component roots and the number of input positions adjacent
to the exceptional gates is small. A probe that supplies an absorbing
input to an OR or AND component lets us preserve its root by fixing just
one raw input. For a component where this fails, we fix its raw inputs
individually. Rank-one quadratic probes make the expected additional
cost at most \(1/4\) per component. One accepted probe therefore gives
an accepting subcube whose fixed-coordinate count is at most \(5/4\)
times the structural bound. Comparing the two bounds gives the
coefficient \(1/105\).

\section{Two-corner certificate accounting}\label{sec:ledger}

Let \(f:\{0,1\}^n\to\{0,1\}\) satisfy \(f(0^n)=f(1^n)=1\)
and \(|f^{-1}(1)|\le 2^B\), where \(B\) is a nonnegative integer.
If fixing a set \(S\) of raw input positions forces acceptance,
then
\begin{equation}\label{eq:subcube}
 n-|S|\le B .
\end{equation}
Indeed, the resulting subcube has \(2^{n-|S|}\) points.
This is the counting step underlying the restriction argument of
Hirahara and Santhanam \cite[Lemma~29]{HiraharaSanthanam}.

Fix a circuit \(C\) for \(f\) with \(g\) gates and output wire \(r\).
A state is a pair consisting of a wire and a Boolean value.
At each corner \(b^n\), begin with the demand \((r,1)\) and propagate
backwards. An AND of value \(0\) or an OR of value \(1\) requests
the first absorbing argument in the fixed argument order. An AND of value
\(1\) or an OR of value \(0\) requests both arguments. A NOT requests its
sole argument, and a constant requests none. Every request carries the
argument's value at that corner. Following the gates in evaluation order
shows that fixing all raw input states in a demand trace certifies
acceptance. Let \(D_b\) be the number of raw input demands at corner \(b\).
Equation~\eqref{eq:subcube} gives \(D_b\ge n-B\).

For each gate \(v\), let \(d_v\) be the number of distinct values demanded
at that gate by the two traces, and let \(a_v\) be the number of distinct
argument states it requests across both traces. We have \(a_v\le d_v+1\).
For a single demanded value, an AND or OR requests at most two
states across the two corners. For two distinct demanded values,
one is certified by an absorbing argument, and the other by both
arguments, so the union contains at most three states. The bound also
holds for NOT and constants.

Write \(A\) for the union of the argument-state sets over the gates.
Define the sharing count \(h=\sum_v a_v-|A|\), the unused allowance at
gate \(v\) by \(d_v+1-a_v\), and the combined deficit
\[
  \delta=h+\sum_v(d_v+1-a_v).
\]
Every demanded state other than \((r,1)\) appears in \(A\), and the
root state cannot occur as a requested argument. The distinct input
states at the two corners are disjoint because they have opposite values.
Hence \(1+|A|=D_0+D_1+\sum_v d_v\), and therefore
\begin{equation}\label{eq:ledger}
  D_0+D_1+\delta=g+1,\qquad
  \delta\le g+1-2n+2B .
\end{equation}
This identity is formalized as
\nolinkurl{needInputs_add_slack_eq} in \leansrc{TwoCornerStructure.lean}.

\section{The structural bound}\label{sec:forest}

The following lemma is the structural part of the circuit argument.
It states the two properties of the AND and OR components used in the
lower bound. Appendix~\ref{app:forest} gives the construction, the
count that yields the constant \(84\), and its correspondence with
the formal proof.

\begin{lemma}[Forest boundary]\label{lem:forest}
For \(f,C,B,\delta\) as in Section~\ref{sec:ledger}, there are a set
\(J\subseteq[n]\) of raw input positions and two indexed families of subsets
\(\mathcal U_{\vee},\mathcal U_{\wedge}\) of \([n]\).
If \(R=|\mathcal U_{\vee}|+|\mathcal U_{\wedge}|\) counts the indices, then
\begin{equation}\label{eq:ports}
 |J|+R\le 6B+84\delta .
\end{equation}
If \(x,y\) agree on \(J\), the following conditions imply \(C(x)=C(y)\).
\begin{itemize}
  \item For each \(U\in\mathcal U_{\vee}\), \(x,y\) agree on \(U\), or
        there is an \(i\in U\) with \(x_i=y_i=1\).
  \item For each \(U\in\mathcal U_{\wedge}\), \(x,y\) agree on \(U\), or
        there is an \(i\in U\) with \(x_i=y_i=0\).
\end{itemize}
Empty sets in the families impose no constraint.
\end{lemma}

The bound counts raw input positions at stop gates together with
component roots. A single physical argument position of a stop gate
can contribute a raw input or a root. Counting these contributions
together is needed for \eqref{eq:ports}.

\section{Rank-one quadratic probes}\label{sec:quadratic}

All vector operations in this section are over \(\F\).
For \(a,c,d\in\F^m\) and \(b\in\F\), put
\[
 q_{a,b,c,d}(z)=b+a\cdot z+(c\cdot z)(d\cdot z).
\]
We use the term rank-one quadratic for this family because its quadratic
term is one product of linear forms. We sample the four parameters
independently and uniformly, with multiplicity when different
parameters produce the same function.

\begin{lemma}[Cost of a probe]\label{lem:probe-cost}
Every \(q_{a,b,c,d}\) has De Morgan circuit size at most \(12m+8\).
\end{lemma}

\begin{proof}
An affine form can be computed by starting with a constant and XOR-ing
at most \(m\) selected variables, at cost at most \(4m+1\).
An XOR uses four De Morgan gates, for example
\((u\lor v)\land\neg(u\land v)\).
Use this bound for \(b+a\cdot z\), \(c\cdot z\), and \(d\cdot z\).
One AND and a final XOR give size at most \(3(4m+1)+1+4=12m+8\).
\end{proof}

\begin{lemma}[Constancy of a probe]\label{lem:constant}
For every \(U\subseteq\F^m\) with \(|U|\ge 2\) and \(t\in\F\),
\begin{equation}\label{eq:quadratic}
 (|U|-1)\Pr_{a,b,c,d}\bigl[q_{a,b,c,d}|_U\equiv t\bigr]
 \le \frac14 .
\end{equation}
\end{lemma}

\begin{proof}
Let \(H\) be the affine span of \(U\), let its dimension be \(r\), and let
\(V\) be its direction space. Conditional on \(c,d\), there is at most
one affine function on \(H\) whose sum with \((c\cdot z)(d\cdot z)\)
is \(t\) on \(U\). This follows because an affine function on \(H\) is
determined by its values on an affine basis in \(U\). The restriction
of \(b+a\cdot z\) to \(H\) is uniform among the \(2^{r+1}\) affine
functions on \(H\). Thus the probability in \eqref{eq:quadratic} is
\(2^{-r-1}\) times the probability that the product of the two linear
forms is affine on \(U\).

If \(|U|-1\le 2^{r-1}\), this already proves the claim.
Suppose next that
\(2^{r-1}<|U|-1\le 3\cdot 2^{r-2}\).
Fix a nonzero direction in \(V\) and partition \(H\) into pairs in
that direction. Since \(|U|\ge 2^{r-1}+2\), at least two pairs are
contained in \(U\). Their union is an affine plane with independent
directions \(u,v\). Constancy of the probe on this plane forces
\[
 (c\cdot u)(d\cdot v)+(c\cdot v)(d\cdot u)=0 .
\]
The affine term contributes zero to this second difference.
The four displayed linear evaluations are
uniform, and \(10\) of the \(16\) binary \(2\times2\) matrices are
singular. The probability in \eqref{eq:quadratic} is therefore at
most \(2^{-r-1}\cdot 5/8\), giving
\((3\cdot 2^{r-2})2^{-r-1}\cdot 5/8=15/64<1/4\).

In the remaining case, \(|U|-1>3\cdot 2^{r-2}\), so \(r\ge 3\).
For every pair of independent directions in \(V\), the parallel
affine planes partition \(H\). Since \(|U|>3|H|/4\), one plane in
each such partition is contained in \(U\). Consequently every
\(2\times2\) minor of the restrictions of \(c,d\) to a basis of \(V\)
vanishes. These two uniform linear forms on \(V\) are dependent
with probability \((3\cdot 2^r-2)/2^{2r}\le 3/2^r\): one form
is zero, or both are equal and nonzero. As \(|U|-1<2^r\), the
product in \eqref{eq:quadratic} is at most \(3/2^{r+1}\le 3/16\).
\end{proof}

\section{From the forest boundary to the circuit lower bound}

\begin{theorem}[Sparse functions accepting quadratic probes]\label{thm:generic}
Let \(e:[n]\hookrightarrow\F^m\) be an injection, and let
\(f:\{0,1\}^n\to\{0,1\}\) have at most \(2^B\) accepting inputs.
If \(f\) accepts every input
\((q_{a,b,c,d}(e(i)))_{i\in[n]}\), then
\[
  422n\le 210\bigl(\cdm(f)+1\bigr)+437B .
\]
\end{theorem}

\begin{proof}
Take a minimum circuit \(C\) for \(f\), and let \(g=\cdm(f)\).
The probe family contains both constant inputs, so
Sections~\ref{sec:ledger} and~\ref{sec:forest} apply.
Take \(J,\mathcal U_\vee,\mathcal U_\wedge\) from
Lemma~\ref{lem:forest}. Sample a probe \(x\) via \(e\).
For each nonempty \(U\in\mathcal U_\vee\), mark one coordinate
where \(x_i=1\), if there is one, and mark all of \(U\) otherwise.
For each nonempty \(U\in\mathcal U_\wedge\), do the same with \(0\).
Let \(P\) be the union of marked coordinates.
The expected cost for a nonempty \(U\) is bounded by
\[
  1+(|U|-1)\Pr[x|_U\ \text{has no absorbing coordinate}]\le 5/4.
\]
For \(|U|=1\) the cost is one, and otherwise the inequality is
Lemma~\ref{lem:constant} applied to \(e(U)\). An empty set
costs zero. Taking the union can only reduce the sum of these costs.
Choose a probe \(x\) for which \(|P|\le 5R/4\).

The probe \(x\) is accepted. Any \(y\) agreeing with \(x\) on
\(P\cup J\) satisfies the hypotheses of Lemma~\ref{lem:forest}.
The resulting accepting subcube, \eqref{eq:ports}, and
\eqref{eq:ledger} give
\[
 \begin{aligned}
 n &\le B+|P\cup J|\\
   &\le B+|J|+\tfrac54 R\\
   &\le B+\tfrac54(6B+84\delta)=\tfrac{17}{2}B+105\delta\\
   &\le \tfrac{17}{2}B+105(g+1-2n+2B).
 \end{aligned}
\]
Rearranging gives the stated integer inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Set \(L=\lceil\log_2(m+s+1)\rceil\). For a circuit with \(j\le s\)
gates, number the input wires and then the gate outputs in topological
order from \(1\) to \(m+j\). Since \(2^L\ge m+s+1\), every wire index
fits in \(L\) bits and \(0\) is available for a missing argument.
Use two \(L\)-bit fields for \(j\) and the output wire. Encode the
gates in order, giving each gate three bits for its operation and
two \(L\)-bit argument fields. Three bits cover the five operation
types, counting the two constants separately. Fill unused argument
fields with zero, and pad the list to \(s\) records with all-zero
records. The field \(j\) determines the end of the actual gate list.
Thus each description determines at most one represented function,
and
\[
  2L+s(2L+3)\le (s+1)(2L+3)=B(m,s).
\]
There are at most \(2^{B(m,s)}\) represented functions of size
at most \(s\). Samuel Schlesinger's Lean lemma
\nolinkurl{card_computableFunctions_le_two_pow} obtains the same exponent
from a \href{https://github.com/mrlzla/cslib-frontier/blob/\leancommit/CslibFrontier/Computability/Circuit/Boolean/CountingBound.lean}{factorial circuit count}.

Index the \(N\) positions of the truth table by all of \(\F^m\).
By Lemma~\ref{lem:probe-cost}, every probe is accepted by
\(\mcsp_m[s]\) when \(s\ge 12m+8\). Apply
Theorem~\ref{thm:generic} with \(n=N\) and \(B=B(m,s)\).
\end{proof}

\section{Scope and formal verification}

The lower bound concerns deterministic circuits for the exact decision
problem in the specified De Morgan basis. Both the gate basis of
the decision circuit and the perfect acceptance of the probes are used
in the proof. In particular, the gate allowance in
Section~\ref{sec:ledger} uses the difference between absorbing and
nonabsorbing values of AND and OR. The probabilistic full-binary-basis
lower bound required by the magnification theorem of Chen, Li, and
Yang remains open for these slices. At a fixed polynomial cutoff
on the represented arity, the bound is linear in \(N\). The
deterministic magnification route of McKay, Murray, and Williams
requires growth beyond such a bound \cite{MMW}.

The formalization uses CSLib \cite{CSLib}. The accompanying
cslib-frontier development \cite{ForestArtifact} is pinned at commit
\href{https://github.com/mrlzla/cslib-frontier/commit/\leancommit}{\texttt{\leancommitshort}}.
This revision incorporates the forest review changes and uses one
corner-indexed interface for the OR and AND arguments.
The file \nolinkurl{Threshold.lean}, available with the verification
materials at \url{https://mrlzla.github.io/papers/mcsp-super-2n/}, instantiates the
sparse-function inequality from \leansrc{SuperTwoN.lean} for general
\(s\), for \(s=13m\), and for both finite examples.
The audited declarations use Lean's standard axioms
\nolinkurl{propext}, \nolinkurl{Classical.choice}, and \nolinkurl{Quot.sound}.
Appendix~\ref{app:forest} specifies which structural claims are
checked by which declarations.

\paragraph{Acknowledgments and tool use.}
Samuel Schlesinger's circuit ledger inspired the use of a common
accounting framework for the two corner demands \cite{FrontierLedger}.
The Lean development reuses the shared certificate-counting
implementation contributed through \texttt{chris-ai1} \cite{FrontierCounting}.
We thank Erik Demaine for helping coordinate the cslib-frontier review.
The review helped consolidate the forest API,
remove unused lemmas, and identify existing Mathlib results for reuse.
OpenAI Codex assisted with Lean proof development and refactoring,
verification of the threshold specializations, and drafting and
editing this manuscript. The finite theorem statements were checked
with Lean~4.

\appendix
\section{The forest construction and the port count}\label{app:forest}

This appendix specifies the structural component of the formal proof.
We describe the gate classes, the certificate bypass, and the five
charge bounds that give \eqref{eq:ports}. The reachability statements
and charge bounds used here are provided as Lean proofs at the pinned
revision. Table~\ref{tab:formal} identifies the declarations.

\subsection{Cuts, stop gates, and clean components}

Use the demand traces and the order on the two arguments from
Section~\ref{sec:ledger}. Let \(A_{\mathrm{unused}}\) be the gates with
positive unused allowance and put \(a=|A_{\mathrm{unused}}|\).
Retain \(h\) for the sharing count, so \(a+h\le\delta\).
Let \(A_{\neg}\subseteq A_{\mathrm{unused}}\) be the NOT gates.
A \emph{repeated reader} requests a state also requested by a different
gate. The number of such readers is at most \(2h\), because a state
requested by \(j\ge2\) gates contributes \(j-1\) to \(h\) and
\(j\le2(j-1)\).

A demand is reversed at corner \(b\) if its value is \(1-b\).
Outside \(A_{\mathrm{unused}}\) and the gates with a reversed demand, only three
gate types occur.
\begin{itemize}
  \item An OR gate demanded only at \(0^n\) has value \(0\).
  \item An AND gate demanded only at \(1^n\) has value \(1\).
  \item An AND or OR gate demanded at both corners has values \(0\)
        and \(1\), respectively.
\end{itemize}
To see this, note that a gate outside \(A_{\mathrm{unused}}\) must meet
its full allowance. This excludes NOT and constants and gates with
a repeated argument. A gate demanded at just one corner must request
two distinct argument states.
At a doubly demanded AND or OR the controlling corner requests one
argument and the other corner requests both. The argument chosen at
the controlling corner is called the \emph{dual child}, and the other is
the \emph{side child}. The dual child carries values \(0,1\) at the
two corners and is itself requested at both.

Let \(E_0\) consist of gates in \(A_{\mathrm{unused}}\), gates with reversed demands,
and doubly demanded gates outside those first two sets whose side
child does not carry the pair \(0,1\). Call a doubly demanded gate
outside \(E_0\) a \emph{clean dual gate}. The first set of cut gates
is \(E_0\) together with the repeated readers. The set \(S\) of
\emph{stop gates} consists of these cut gates and all gates whose
output a gate of \(A_{\mathrm{unused}}\) reads. The full cut \(K\) consists of \(S\)
together with the set \(E\) of clean dual gates whose dual child
is a gate of \(E_0\).
For \(b\in\{0,1\}\), let \(K_b\) be the gates in \(K\) whose value
at \(b^n\) is \(b\), and let \(D=K_0\cap K_1\).
Thus
\begin{equation}\label{eq:both-cuts}
 |K_0|+|K_1|\le |K|+|D|.
\end{equation}

Join a clean dual gate to its dual child when both gates are outside
\(K\) and have the same opcode. These edges form directed paths.
Each gate has at most one dual child, and two parents of the same
child would request the same state and be repeated readers.
A top is the gate from which the backward path enters a segment.
It is a gate that is no other gate's dual child along these edges.
Let \(T_\vee\)
and \(T_\wedge\) be the OR and AND tops.

An eligible OR gate lies outside \(S\) and is demanded at the false
corner with value \(0\). An eligible AND gate lies outside \(S\)
and is demanded at the true corner with value \(1\).
The roots of each type are the corresponding segment tops, the
eligible gates from \(E\), and the eligible gates whose outputs are
read by a stop gate. Starting at a root and following same-type
eligible children, stop at any other root. The input set for this
root consists of the raw input positions read directly by a gate
reached in this traversal. These are the indexed families in
Lemma~\ref{lem:forest}. Finally, \(J\) is the set of raw input
positions read by stop gates.

\subsection{Certifying agreement through the components}

The routing proof establishes two properties of this construction.
Every gate outside the interiors of the components is either a
root or a stop gate. A stop gate that is outside the interiors and
is not a root has gate arguments outside the interiors as well.
For a gate inside a component, an argument that is not a raw input
or another member of that component is also outside the interiors.
Here an interior member is any member distinct from its root.
The routing assertions follow from the uniqueness of requested
parents outside the cut and from the definition of the roots at
entries into the stop set. Their formal proofs are
\nolinkurl{exists_forest_member}, \nolinkurl{outside_gate_is_stop},
\nolinkurl{outside_of_child}, and
\nolinkurl{forest_trace_eq_of_input_agreement} in
\leansrc{MonotoneForest.lean}.

Evaluate the boundary gates in topological order on the two inputs
being compared. At a stop gate whose value has not already been
preserved through a root, its raw arguments agree by the definition
of \(J\), and its gate arguments agree by induction. At an OR root,
a fixed raw \(1\) at any member forces the root to \(1\) on both inputs
by propagation along OR gates. A fixed raw \(0\)
does the corresponding job for an AND root. If no such raw input is
specified, agreement on the entire raw input set and on earlier
boundary gates gives agreement at the root by induction within the
component. The output is outside the interiors, so it agrees.
This proves the preservation assertion of Lemma~\ref{lem:forest}
from the routing properties. The induction handles both raw inputs
and earlier boundary values entering the component.

\subsection{Bounding the number of segment tops}

For \(b=1\), bypass each OR top at the true corner by following only
its side child. For \(b=0\), bypass each AND top at the false corner
in the same way. Exclude a top from the bypass if its side child
reaches a cut gate by following ordinary \(b\)-corner selected pins
through wires outside the ordinary demand. Denote the two sets of
excluded tops by \(P_1,P_0\). The induction proving that the bypass
still certifies acceptance uses that the side child has value \(b\)
at that corner. Consequently at most \(B\) raw inputs are omitted
from either bypass certificate.

For each fixed \(b\), consider the original \(b\)-demanded gates
of value \(b\) outside the full cut that are not visited by the
bypass. Partition them into branching gates and one-child gates
according to the number of requested wires at corner \(b\).
Write \(A_b\) for the branching gates and \(H_b\) for the
nonexcluded tops visited by the bypass. The boundary wires of this
count consist of the omitted raw inputs, the outputs of gates in \(K_b\),
and wire targets of ordinary requests entering the bypass demand from
outside the full cut and outside the bypass. Denote this wire set by \(L_b\).

\begin{samepage}
The segment calculation uses four bounds.
\begin{align*}
  |H_b| &\le B+|D|,\\
  |L_b| &\le B+|K_b|+|H_b|+|A_{\neg}|,\\
  |A_b|+|H_b| &\le |L_b|,\\
  |T_b\setminus P_b| &\le |A_b|+|L_b|,
\end{align*}
where \(T_1=T_\vee\) and \(T_0=T_\wedge\).
\end{samepage}
For the first inequality, the visited tops are mapped to the ends
of their clean dual paths. A raw endpoint is omitted by the bypass
and a gate endpoint carries both corner values. The bypass avoids
the paths below its selected tops, which rules out nesting of
two visited tops with the same endpoint. The wire count for \(L_b\)
uses the alternative-demand entries, charged to visited tops and
unused NOT gates. For the third inequality, all clean source
edges have distinct targets, and the dual-child edges from visited
tops supply additional targets. If there are \(u\) one-child gates,
this counts \(2|A_b|+u+|H_b|\) targets among at most
\(|A_b|+u+|L_b|\) available wires. For the last inequality, map a
nonexcluded top to the dual child at the bottom of its clean
monochromatic segment. This child is a branching gate or a
boundary wire. Unique clean parents give injectivity.

Combining the four inequalities gives, for \(b=0,1\),
\begin{equation}\label{eq:top-budget}
 |T_b|\le |P_b|+3B+2|K_b|+|D|+2|A_{\neg}|.
\end{equation}
The avoidance, injection, and entry-count claims used here are
formalized in \leansrc{MonotoneForest/Segments.lean} and
\leansrc{MonotoneForest.lean}. In particular
\nolinkurl{card_segment_tops_exact} combines these counts
with the accepting-subcube bound.

\subsection{Combining the physical port charges}

The two traces allow the repeated-state charge to be split by
polarity. If \(h_b\) counts repeated requests for value \(b\)
with multiplicity beyond the first, then \(h_0+h_1=h\).
For any set of requested states of value \(b\), their total
occurrences are at most the size of the set plus \(h_b\).
The local classification and this charging rule give the
following inequalities. The declaration names identify the
finite combinatorial proofs.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Inequality & Lean declaration in \leansrc{MonotoneForest/Segments.lean}\\
\midrule
\(|P_0|+|P_1|\le 10a+11h\) & \nolinkurl{card_pureH0Bad_add_pureH1Bad_le_tight}\\
\(2|K|+2|A_{\neg}|\le 26a+19h\) & \nolinkurl{card_cutNode_add_badNot_le_tight}\\
\(2|D|\le 12a+13h\) & \nolinkurl{card_dualCutNodes_le}\\
\(2|E|\le 4a+5h\) & \nolinkurl{card_enteredByOtherBad_le_tight}\\
\(|S|+|A_{\neg}|\le 11a+7h\) & \nolinkurl{card_stopGate_add_badNot_le_tight}\\
\bottomrule
\end{tabular}
\end{center}
For example, the stop count combines the charge for \(E_0\),
the at-most-\(2h\) repeated readers, and at most
\(2a-|A_{\neg}|\) distinct argument wires of gates in \(A_{\mathrm{unused}}\).
The bound for \(E\) charges requests of both polarities at the
dual child. The bound for \(D\) counts only exceptional roles
at gates carrying \(0,1\), the two values that can be charged
at both corners in \eqref{eq:both-cuts}.
The excluded-top bound follows their side paths to cut gates
and charges endpoints with the corresponding requested polarity.
These counts use repeated requests with their multiplicities,
even when several exceptional roles belong to the same gate.

A root is a segment top, an eligible gate in \(E\), or a target
of a stop gate. The last category and the inputs in \(J\)
are distinct wire targets of stop-gate argument ports. Thus,
with \(R\) as in Lemma~\ref{lem:forest},
\[
 R+|J|\le |T_\vee|+|T_\wedge|+|E|+2|S|.
\]
Substituting \eqref{eq:top-budget} and \eqref{eq:both-cuts}, the
right side is at most
\[
 6B + (|P_0|+|P_1|)
 + (2|K|+2|A_{\neg}|)
 +4|D|+|E|+2(|S|+|A_{\neg}|).
\]
The five charge bounds give
\(R+|J|\le 6B+84a+\tfrac{145}{2}h
 \le 6B+84\delta\), as required.
The joint charge is checked as
\nolinkurl{card_stopInputs_and_roots_le_ports}.

\subsection{Proof map}

Table~\ref{tab:formal} maps the main claims to their definitions and
proofs in the source. Private declarations in the table are named
for source inspection. The supplementary axiom audit invokes the
public endpoints.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.25\linewidth}%
                   >{\raggedright\arraybackslash}p{0.67\linewidth}@{}}
\toprule
Claim & Lean declaration and source\\
\midrule
Corner demand count &
  \nolinkurl{needInputs_add_slack_eq}, \nolinkurl{card_needInputs_ge_of_sparse},
  \leansrc{TwoCornerStructure.lean}\\
Segment bypass and hit count &
  \nolinkurl{card_altNeed_compl_le_of_sparse}, \nolinkurl{card_segment_hits},
  \leansrc{MonotoneForest/Segments.lean}\\
Forest ports and perturbation &
  \nolinkurl{card_stopInputs_and_roots_le_ports},
  \nolinkurl{stopReaders_perturbation_invariant}, \leansrc{MonotoneForest.lean}\\
Rank-one probe count and selected mask &
  \nolinkurl{card_quad_const_mul_le}, \nolinkurl{exists_reindexed_quad_forest_mask_grounded},
  \leansrc{SuperTwoN.lean}\\
Finite lower bound &
  \nolinkurl{quad_reindexed_forest_size_ports},
  \nolinkurl{mcspSquare_quad_super_twoN_ports},
  \leansrc{SuperTwoN.lean}\\
\bottomrule
\end{tabular}
\caption{Correspondence between the proof and the pinned Lean development.}
\label{tab:formal}
\end{table}

\end{document}